\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Faithful monodromy of rank-two connections on the Gaussian lattice},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\ii}{\mathrm i}

\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\allowdisplaybreaks[1]
\author{Rui Hao}
\date{}
\newcommand{\OO}{\mathcal O}
\newcommand{\UU}{\mathcal U}

\newcommand{\slie}{\mathfrak{sl}_2(\C)}
\newcommand{\SL}{\mathrm{SL}_2(\C)}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\ad}{ad}
\dedicatory{\upshape This is the twenty-ninth paper in the series \emph{Complex Geometry of Integers}.}
\title[Faithful monodromy on the Gaussian lattice]{Faithful monodromy of rank-two connections on the Gaussian lattice}
\begin{document}
\begin{abstract}
We fix a meromorphic differential with simple poles and nonzero residues
on a closed discrete subset of the plane. It forms the upper entry of
a rank-two system with zero diagonal. Only the entire lower entry is
allowed to vary. For any $n$ distinct radial meridians the monodromy map is
a submersion at every parameter, with target the $n$-fold product
of the nonidentity unipotent class. A slice of $2n$ polynomial directions suffices.
A single random entire perturbation almost surely gives faithful
monodromy, with trace two precisely on the identity and conjugates of
powers of meridians. A sum of five translates of a Gaussian divisor
kernel supplies a rotation-invariant example on the punctured square
lattice. For faithful monodromy with at least two punctures, four
traces taken after appending fixed reference loops distinguish all
based homotopy classes, and three never suffice.
\end{abstract}
\maketitle

\section{Varying one entry of the connection}

\noindent\textbf{Two loops with the same winding numbers.}
Let $P$ and $Q$ be loops from the same base point, each circling
a different puncture once. The paths $PQ$ and $QP$ have the same
winding numbers. To detect the order, append a
fixed reference loop $R$ to the unknown loop $w$ and record
$\tr T(wR)$. We use column solutions, so $T(wR)=T(R)T(w)$.
Here $PQ$ means $P$ followed by $Q$, and $1$ denotes the constant loop.

For a numerical illustration take
\[
 U=T(P)=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 V=T(Q)=\begin{pmatrix}1&0\\5&1\end{pmatrix}.
\]
The two transports are $T(PQ)=VU$ and $T(QP)=UV$. Their readings are
\[
 \begin{array}{c|rrrr}
 w\ \backslash\ R & 1 & P & Q & PQ\\ \hline
 PQ & 7 & 12 & 12 & 47\\
 QP & 7 & 12 & 12 & 22
 \end{array}
\]
The first three readings agree by cyclic invariance of the trace.
In the last column we compare $\tr((VU)^2)$ with $\tr(VUUV)$.
Replacing $1$ and $5$ in the off-diagonal entries by $p$ and $q$
gives a difference of $(pq)^2$, here $25$. Theorem~\ref{four}
proves that for faithful monodromy with at least two punctures
four fixed references suffice for every based class, and that
every choice of three misses some pair.

\smallskip
\noindent\textbf{The connection.}
A strictly upper triangular system of rank two records only
periods. All commutators then have trivial transport. We fill
the lower entry with an entire differential while keeping the
position and principal part of every pole fixed. This gives
independent local control of finitely many monodromy matrices.
A single choice of the lower entry distinguishes all based
homotopy classes, even for infinitely many punctures.

Let $S$ be a nonempty closed discrete subset of $\C$, let
$Y=\C\setminus S$, and let $\omega$ be a meromorphic differential
on $\C$ with poles exactly at $S$, all simple. Write
\[
 E=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
 F=\begin{pmatrix}0&0\\1&0\end{pmatrix},\qquad
 D=[E,F]=\operatorname{diag}(1,-1).
\]
For an entire function $f$ consider the system
\begin{equation}\label{system}
      \dd U=(E\omega+F\,\dd f)U .
\end{equation}
We fix this frame and write $uv$ for traversal of $u$ followed
by $v$. Thus $T_f(uv)=T_f(v)T_f(u)$, and $w\mapsto T_f(w)^{-1}$ is a
representation. All transports have determinant one. Flatness follows
from holomorphy in one variable on $Y$.

Choose $s_*\in Y$ off the real lines through pairs of distinct points of
$S$. For $s_j\in S$ let $m_j$ go from $s_*$ along the segment towards
$s_j$, make a small positive circle about $s_j$ and return along the
segment. We call these loops radial meridians. Write
\[
 \UU=\{T\in\SL:\tr T=2,\ T\ne I\}.
\]
This is the connected two-dimensional conjugacy class of $I+E$.
Indeed, the Jordan form gives transitivity, since a conjugating
matrix can be multiplied by a scalar to give determinant one. The
centralizer in $\slie$ is $\C E$.

\begin{theorem}[Local control]\label{local}
For any distinct $s_1,\ldots,s_n\in S$ the map
\[
   f\longmapsto \big(T_f(m_1),\ldots,T_f(m_n)\big)\in\UU^n
\]
has surjective differential at every entire $f$, already on
polynomial variations. Through every such $f$ there is an affine
slice of $2n$ complex polynomial directions on which the map is
locally biholomorphic. This number of directions is minimal.
\end{theorem}

The assertion concerns the individual matrices in one common frame.
The matrices may be varied in an open neighborhood in the indicated
product. We do not prescribe infinitely many matrices simultaneously.

\begin{theorem}[Faithfulness]\label{faithful}
Fix an entire function $f_0$ and nonzero complex numbers $b_j$ such
that $\sum_{j\ge1}|b_j|R^j<\infty$ for every $R>0$. Let $a_j$ be
independent random variables uniform on $[-1,1]$, and put
\begin{equation}\label{random}
      f(s)=f_0(s)+\sum_{j\ge1}a_j b_j s^j.
\end{equation}
With probability one the monodromy of \eqref{system} is faithful.
For the same set of full probability, $\tr T_f(w)=2$ holds precisely
when $w$ is the identity or is conjugate to a nonzero power of a
meridian.
\end{theorem}

For example one may take $b_j=\ii\eps/(j!)^2$ for any $\eps>0$.
The perturbations then tend to zero uniformly on each compact set as
$\eps$ tends to zero, for every choice of the $a_j$.

\subsection*{The lattice and the observations}
Section~\ref{lattice} constructs an explicit differential on
$X=\C\setminus\Z[\ii]$ from two divisor counts. It descends under
$s=x^4$ to a differential $\omega$ satisfying the above hypotheses
on the quotient. A single random parameter works on both surfaces.
For faithful monodromy with at least two punctures,
Section~\ref{traces} proves that four scalar observations
$\tr T_f(wR_j)$ with fixed reference loops $R_j$ suffice to recover
any based class $w$. Even the three conjugacy classes of $wR_j$ in
the fundamental group would be insufficient.

\subsection*{Relation to previous results}
The dependence of monodromy on a logarithmic system can also be
studied on finite-dimensional moduli spaces. Aprodu, Biswas,
Dumitrescu and Heller \cite{ABDH} allow the marked complex structure
to vary and obtain a generic immersion into a character variety under
hypotheses on the genus, the number of marked points and the group.
Here the punctured plane and all polar parts are fixed. The target
retains a frame, and our proof uses polynomial approximation on the
paths joining the base point to the poles. The proof imposes no
growth restriction at infinity on $\omega$ or on the base function
$f_0$. For the trace observations, the four-matrix basis is classical
\cite[Proposition~2.3.1]{Goldman}. We give the matching lower bound
for the prescribed operation of appending a reference loop.

\section{The differential of the monodromy map}\label{variation}

\subsection{A solution normalized at a pole}
Fix one of the selected points $s_j$ and set $z=s-s_j$,
$r=\Res_{s_j}\omega\ne0$, $R=rE$. The coefficient in
\eqref{system} near the point is $(R/z+B(z))\dd z$ with $B$
holomorphic. On a slit disk a fundamental matrix has the form
\begin{equation}\label{frame}
 \Psi=P(z)z^R,\qquad z^R=I+R\log z,\qquad P(0)=I .
\end{equation}
For completeness, $zP'=[R,P]+zBP$, so for $P=\sum P_nz^n$ and
$B=\sum B_nz^n$ the recurrence is
\[
 P_n=(nI-\ad R)^{-1}\sum_{k+l=n-1} B_kP_l,\qquad n\ge1.
\]
Here $\ad R$ denotes the endomorphism $A\mapsto[R,A]$.
Its cube vanishes, giving $\|(nI-\ad R)^{-1}\|\le C/n$.
With an operator norm, the scalar solution
$p'=C(\sum\|B_k\|z^k)p$, $p(0)=1$, majorizes this series.
The majorization is locally uniform in any finite collection of
holomorphic parameters entering $f$, by taking common coefficient
bounds on a smaller disk. Thus $P$ exists and depends holomorphically
on these parameters. The determinant of $\Psi$ is constant and equal
to one by the trace condition and $P(0)=I$.

Continue the branch in \eqref{frame} along the segment to $s_*$,
put $C_j=\Psi(s_*)$ and $M_j=I+2\pi\ii rE$. The logarithm changes
by $2\pi\ii$ after one turn, whence
\begin{equation}\label{mon}
                  T_f(m_j)=C_j M_j C_j^{-1}.
\end{equation}
In particular the monodromy lies in $\UU$ for every parameter.
Along any fixed path disjoint from the poles, the iterated integral
series for transport converges normally on bounded parameter sets.
Indeed its degree $l$ term is bounded by the $l$th power of the
integral of the coefficient norm divided by $l!$. It follows that
the transports are holomorphic in finite-dimensional affine
parameters and continuous under compact convergence of $f$, which
also implies compact convergence of its derivative.

\subsection{Independent variations along the segments}
Let $\delta$ denote differentiation at zero for the change $f+th$,
with $h$ a polynomial. Then
\[
 \dd(\Psi^{-1}\delta\Psi)=\Psi^{-1}F\Psi\,h'(s)\dd s .
\]
Since the residue is fixed, $\Psi^{-1}\delta\Psi=
z^{-R}P^{-1}(\delta P)z^R$ tends to zero along the segment as
$z\to0$. In fact $\delta P=O(z)$ there. Denoting the segment
oriented from $s_j$ to $s_*$ by $\gamma_j$, we obtain
\begin{align}
 L_j&=C_j^{-1}\delta C_j
        =\int_{\gamma_j}\Psi_j^{-1}F\Psi_j\, h'(s)\dd s,\label{int}\\
 \delta T_f(m_j)&= C_j[L_j,M_j]C_j^{-1}.\label{bracket}
\end{align}
Here the subscript on $\Psi_j$ specifies the normalization at
$s_j$. Near that endpoint its kernel has the expansion
\begin{equation}\label{sing}
 \Psi_j^{-1}F\Psi_j
   = F-r(\log z)D-r^2(\log z)^2 E
        +O\big(|z|(1+|\log z|^2)\big).
\end{equation}
This follows by inserting $P^{-1}FP=F+O(z)$ and multiplying the two
logarithmic factors in \eqref{frame}. In particular the kernel is
absolutely integrable.

\begin{proof}[Proof of Theorem~\ref{local}]
The map $L\mapsto C_j[L,M_j]C_j^{-1}$ identifies
$\slie/\C E$ with the tangent space to the orbit at $T_f(m_j)$.
Suppose the classes of the integrals in \eqref{int} do not jointly
span $(\slie/\C E)^n$ as $h$ varies. There are then complex
linear functionals $\lambda_j$ on $\slie$, each zero on $E$ and
not all zero, with
\[
 \sum_{j=1}^n\int_{\gamma_j}
     \lambda_j(\Psi_j^{-1}F\Psi_j)\,p(s)\dd s=0
       \qquad\text{for every polynomial }p .
\]
We used the existence of a polynomial primitive for every $p$.

The union of the $n$ closed segments is compact with empty interior
and connected complement. Indeed the segments only meet at $s_*$,
and a point outside their union can move radially away from $s_*$
to a surrounding circle without meeting any of them. By
Mergelyan's theorem \cite{Mergelyan} every continuous function on
this union is a uniform limit of polynomials. Absolute integrability
therefore permits arbitrary continuous tests supported inside any
one segment. It follows that
$\lambda_j(\Psi_j^{-1}F\Psi_j)=0$ throughout each open segment.
Dividing \eqref{sing} after applying $\lambda_j$ by $\log z$ and
taking the limit gives $\lambda_j(D)=0$. Taking the limit a second
time without division gives $\lambda_j(F)=0$. Together with
$\lambda_j(E)=0$ these equalities are a contradiction.

Select $2n$ polynomials whose differentials under the map form a
basis of the tangent space. The complex inverse function theorem on
their affine span proves the claim. Fewer complex directions cannot
span a space of dimension $2n$.
\end{proof}

\section{One function for all based loops}

Every compact set meets $S$ in finitely many points. Exhausting the
plane by disks centered at $s_*$ with boundaries avoiding $S$ shows
that the meridians form a free basis of $\pi_1(Y,s_*)$. In each disk
this follows by cutting along the radial paths, or by retracting the
punctured disk onto the union of paths and small circles. When
enlarging the disk one can shrink the circles without changing the
old generators. Every loop and every homotopy used in a relation have
compact image, so the finite basis assertions pass to the union.

\begin{lemma}\label{nonidentity}
Let a cyclically reduced word involve at least two distinct
generators among $m_1,\ldots,m_n$. The trace of the word minus two
is a nonzero regular function on $\UU^n$.
\end{lemma}
\begin{proof}
After a cyclic permutation, combine the powers into blocks with
indices $j_1,\ldots,j_l$ and nonzero signed exponents
$d_1,\ldots,d_l$. Use the order of matrix multiplication. Then
$j_{a+1}\ne j_a$, including $j_{l+1}=j_1$. On a chart in $\UU$
write
\[
 A_j=I+c_jN(v_j),\qquad
 N(v)=\binom{1}{-v}\begin{pmatrix}v&1\end{pmatrix},
 \qquad c_j\in\C^\times,\quad v_j\in\C.
\]
Since $N(v)^2=0$, one has $A_j^d=I+dc_jN(v_j)$ for every integer
$d$. The homogeneous term of degree $l$ in the $c_j$ in the trace
of the product is
\[
 \prod_{a=1}^l d_a c_{j_a}(v_{j_a}-v_{j_{a+1}}).
\]
It comes from selecting the rank-one term in every block and is
nonzero as a polynomial, even when indices recur. The inverse of
a determinant-one matrix is polynomial in its entries, so the
function is regular on the whole product.
\end{proof}

\begin{proposition}\label{avoid}
For the law \eqref{random}, given a finite list of distinct meridians
and any proper complex analytic subset of the corresponding
$\UU^n$, the probability of landing in that subset is zero.
\end{proposition}
\begin{proof}
Let $K$ be the image of $[-1,1]^{\N}$ under \eqref{random} in the
space of entire functions with the compact-open topology. Uniform
convergence on each disk makes this map continuous, so $K$ is
compact. For each $N$ consider the functions in $K$ at which the
first $N$ directions $b_1s,\ldots,b_Ns^N$ give full complex rank.
These sets are relatively open by continuity of the finite
derivatives. This continuity also follows from the integral series
by Cauchy's formula in the variation parameters. They are increasing
and cover $K$ by Theorem~\ref{local}, since the constant term plays
no role. Hence a single $N$ works throughout $K$.

Fix any tail $a_{N+1},a_{N+2},\ldots$. Allow the first $N$
coefficients to vary over $\C^N$. The map is holomorphic and at the
origin a submersion, so its image contains a nonempty open set.
A proper analytic subset of the connected manifold $\UU^n$ has
empty interior. Its inverse image is therefore a proper analytic
subset of $\C^N$. The intersection of this inverse image with the
real cube has real Lebesgue measure zero. To see this, use a
countable cover by polydisks centered at real points with a nonzero
local defining function on each that meets the inverse image.
In one variable the zeros are isolated. In higher dimension a
nonzero Taylor coefficient in the last variable is a nonzero
holomorphic function of the other variables, so induction and
Fubini give the claim. Integrating over the tails completes the
proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{faithful}]
For any nontrivial word, cyclic reduction gives either a power
$m_j^d$ with $d\ne0$ or one of the words in
Lemma~\ref{nonidentity}. In the first case \eqref{mon} gives a
conjugate of $I+2\pi\ii drE$, which is never the identity and
always has trace two. In the second case trace two occurs with
probability zero by Proposition~\ref{avoid}. There are countably
many finite words, so these conclusions hold simultaneously.
\end{proof}

\begin{remark}
For a fixed finite set of meridians, Proposition~\ref{avoid} also
applies simultaneously to all polynomial relations over a fixed
countable field that do not vanish identically on $\UU^n$. The real
random coefficients need not give a density with respect to complex
volume for this conclusion.
\end{remark}

\section{A differential on the Gaussian lattice}\label{lattice}

We give an arithmetic construction of a simple pole at every lattice
point while keeping the symmetry $x\mapsto\ii x$. Let
$\OO=\Z[\ii]$, $X=\C\setminus\OO$ and
\[
 S=\{\alpha^4:\alpha\in\OO\},\qquad
 Y=\C\setminus S,\qquad \pi:X\longrightarrow Y,\quad s=x^4 .
\]
The set $S$ is closed and discrete, and $\pi$ is an unbranched
four-sheeted covering since $0$ is among the punctures. The
unshifted divisor weights defined below vanish at every Gaussian
prime. Translating by four points restores all missing poles.

\subsection{Two ideal counts}
For $\alpha\in\OO\setminus\{0\}$ let $g(\alpha)$ count ideals $J$
with $(\alpha)\subsetneq J\subsetneq\OO$. Let $r(\alpha)$ count
those generated by positive rational integers. Set $g(0)=r(0)=0$.
For a nonzero $\alpha=a+\ii b$, write $c=\gcd(|a|,|b|)$ and let
$\tau$ count positive rational integer divisors. Unique factorization
in the Euclidean ring $\OO$ gives
\begin{align}
 g(\alpha)&=\prod_{\varpi\mid\alpha}(1+v_\varpi(\alpha))
              -2+\ind_{\alpha\in\OO^\times},\label{count}\\
 r(\alpha)&=\tau(c)-1-
           \ind_{\alpha\in\OO^\times\Z_{\ge2}}.\nonumber
\end{align}
One prime from each associate class occurs in the product. The
second formula counts the integers $d>1$ dividing both coordinates
and removes $(d)=(\alpha)$ when it occurs.

Write $w=g+r$. This weight is invariant under units, and
$0\le r\le g$. A factorization $\alpha=\gamma\delta$ has at least
one factor of modulus at most $|\alpha|^{1/2}$. Counting lattice
points in that disk and allowing either factor to be the smaller
one gives $g(\alpha)=O(|\alpha|)$. For a complex coordinate $v$ set
\begin{equation}\label{kernel}
 B(v)=\sum_{[\alpha]\ne[0]}w(\alpha)
                  \frac{4v^3}{v^4-\alpha^4},
\end{equation}
where $[\alpha]$ ranges over unit orbits. This is the sum of four
simple fractions per orbit, with zero terms omitted. On any compact
set avoiding the lattice the tail is bounded termwise by a constant
times $|\alpha|^{-3}$, a summable majorant in two dimensions.
Consequently $B$ has residue $w(p)$ at $p\in\OO$, with residue
zero meaning a regular point. The identity $uB(uv)=B(v)$ holds
for every unit $u$.

\begin{proposition}\label{positive}
The differential
\begin{equation}\label{omega}
   \Omega=\frac1{2\pi\ii}
        \left(B(x)\dd x+\sum_{u\in\OO^\times}
                              B(ux-12)\dd(ux)\right)
\end{equation}
equals $\pi^*\omega$ for a meromorphic differential $\omega$ on
$\C$ with poles exactly at $S$, all simple and with nonzero residues.
The period of $\omega$ about the origin is $12$.
\end{proposition}
\begin{proof}
Rotation permutes the four translated terms and preserves the first
term. The period of $\Omega$ about $p$ is
\[
     \nu_p=\sum_{\alpha\in\{p,p+12,p-12,p+12\ii,p-12\ii\}}
                   w(\alpha).
\]
Each of the two nonassociate primes $2+\ii$ and $2-\ii$ has residue
field of order five. In either field the offsets have residues
$0,\pm2,\pm1$ in some order. Thus each prime divides a point of
the displayed set. If every $g(\alpha)$ there were at most one,
a nonzero point divisible by either prime would be associated to
that prime or its square, by \eqref{count}. Its modulus would be at
most five. The two selected points, allowing zero, would be at
distance at most ten. Distinct points of the set are separated by
at least twelve, so the points must coincide. A common nonzero
point has two distinct prime factors and $g\ge2$. A common zero
forces the set to contain an associate of $12$, again with $g\ge2$.
This proves $\nu_p\ge2$.

Away from zero, invariance gives the descended differential by local
inverse branches, with period $\nu_p$ at $p^4$. Near zero the
invariant Laurent expansion of $\Omega$ has only terms
$x^{4l-1}\dd x$, $l\ge0$. These descend to $s^{l-1}\dd s/4$,
giving period $\nu_0/4$. Now $12$ is associated to
$(1+\ii)^4\cdot3$, with $3$ prime in $\OO$. Thus $g(12)=8$,
$r(12)=4$ and $\nu_0=48$.
\end{proof}

\begin{corollary}\label{pull}
Choose $f$ by \eqref{random}. With probability one the system
\begin{equation}\label{upstairs}
     \dd U=\big(E\Omega+F\,\dd(f(x^4))\big)U
\end{equation}
has faithful monodromy on $X$. Its trace is two precisely on
the identity and conjugates of nonzero powers of single lattice
meridians.
\end{corollary}
\begin{proof}
By Proposition~\ref{positive} and Theorem~\ref{faithful}, the
monodromy on $Y$ is almost surely faithful. The induced map of
fundamental groups is injective by path lifting, proving the first
assertion. For the second, a conjugate of a meridian power can be
represented by a path, the corresponding repeated local circle and
the reverse path. If the puncture is nonzero, the local circle
lifts to a single meridian on the sheet reached by the path. At zero
the exponent must be divisible by four for the lift to close, and
the lifted circle then has one fourth the exponent. These are all
possibilities for trace two by the theorem downstairs. Conversely
each lattice meridian projects to a meridian or its fourth power.
\end{proof}

The lower entry in \eqref{upstairs} is regular even at the lattice
points. This construction adds a second matrix direction to the
divisor differential. The almost sure assertion concerns the full
law \eqref{random}. It leaves open faithfulness on the whole lattice
for the restricted family $f(s)=ts$ with a single parameter $t$.

\section{Four traces with fixed reference loops}\label{traces}

The unknown is a based homotopy class $w$. Each observation appends
a fixed based class $R$ to $w$ and returns $\tr T(wR)$. In
particular $R=1$ is allowed. This scalar is unchanged by a common
change of basis at the base point. All reference classes are chosen
before $w$ is known.

\begin{theorem}\label{four}
For a faithful monodromy as in Theorem~\ref{faithful} with
$|S|\ge2$, or as in Corollary~\ref{pull}, the minimum number of
such observations separating all based classes is four. Three
references fail even if each observation returns the full
conjugacy class of the concatenated word in the fundamental group.
\end{theorem}
\begin{proof}
Choose two free meridians $P,Q$. By faithfulness their nonidentity
unipotent matrices do not commute. Hence the two fixed lines
are distinct, since unipotents fixing the same line are
simultaneously upper unitriangular. In a basis on these lines write
\[
 U=T(P)=I+pE,\qquad V=T(Q)=I+qF,\qquad pq\ne0.
\]
Take references $1,P,Q,PQ$. The observations $t_0,t_1,t_2,t_3$
are the trace pairings of $M=T(w)$ with $I,U,V,VU$.
The four matrices form a basis of the full matrix algebra
\cite[Proposition~2.3.1]{Goldman}. Explicitly $VU=I+pE+qF+pqFE$,
so
\[
 M_{21}=\frac{t_1-t_0}{p},\quad
 M_{12}=\frac{t_2-t_0}{q},\quad
 M_{22}=\frac{t_3-t_1-t_2+t_0}{pq},\quad
 M_{11}=t_0-M_{22}.
\]
The fixed calibration can take $p=1$ and $q=\tr T(PQ)-2$.
The matrix determines $w$ by faithfulness.

For any three references $R_0,R_1,R_2$ put
$A=R_0^{-1}R_1$, $B=R_0^{-1}R_2$ and $w=zR_0^{-1}$. The three
group elements to be observed are then $z,zA,zB$. If $A$ and $B$
do not commute, the distinct choices $z=AB$ and $z'=BA$ give
conjugate elements in each position by cyclic permutation.
If they commute, choose a nonidentity element $C$ commuting with
both. One may take either nonidentity member of the pair, or any
nonidentity element when both are trivial. A nonabelian free group
has trivial center, so there is $z$ with $z'=CzC^{-1}\ne z$.
Again each pair of observations is conjugate. This also rules out
fewer references by allowing repetitions.
\end{proof}

The theorem gives injectivity for exact readings. It gives neither
a stability estimate for noisy traces nor a bound on the length of
a word recovered by enumeration.

\section*{Computational supplement}
The directory \texttt{anc/} contains two Python scripts and their
recorded outputs. Both use the standard library.
The script \texttt{check\_opening.py} computes the eight entries
of the opening table in traversal order and recovers both transport
matrices from their traces. The script \texttt{check.py} compares
the two ideal counts with direct factorization in a finite disk,
checks the five translated weights and tests the trace identities
with integer matrices and reduced words. The proofs above are
independent of these finite checks.

\newpage
\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on monodromy on the Gaussian lattice in the series Complex Geometry of Integers. He selected the comparison of the two loop orders for the opening example to illustrate the role of the fourth trace.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, the numerical example and the verification programs. AI tools generated most of the English manuscript.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}